\documentclass[11pt,a4paper]{article}
\usepackage[margin=28mm,top=25mm,bottom=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,graphicx,tikz}
\usepackage[hidelinks,pdftitle={Two triplewhist tournaments on 17 players}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\TWh}{\mathrm{TWh}}
\newcommand{\A}{\mathcal{A}}
\newcommand{\B}{\mathcal{B}}
\definecolor{ink}{HTML}{1D3042}
\definecolor{pairline}{HTML}{126E75}
\definecolor{tripleline}{HTML}{A24319}
\tikzset{
  round/.style={circle,fill=ink,text=white,inner sep=0pt,minimum size=7.8mm,
                font=\sffamily\bfseries\large},
  two/.style={draw=pairline,line width=1.25pt},
  three/.style={draw=tripleline,line width=1.28pt,line cap=round},
  ring/.style={draw=tripleline,line width=1.05pt,line join=miter,fill=none}
}
\AtEndDocument{%
	\par
	\medskip
	\begin{tabular}{@{}l@{}}%
		{Department of Mathematical Sciences, University of Liverpool,}\\
		{Liverpool, L69 7ZL, United Kingdom}\\
		\textit{E-mail address}: \texttt{andrei.zabolotskii@liverpool.ac.uk}
\end{tabular}}
\begin{document}
\title{Two triplewhist tournaments on 17 players}
\author{Andrei Zabolotskii}
\maketitle
\begin{abstract}
A triplewhist tournament on \(v\) players, \(\TWh(v)\), consists of rounds of disjoint four-player games, with at most one player sitting out in each round; in each game, every player has a partner and two opponents, one of each kind, and over the course of the tournament, each pair of players occurs exactly once in each of the three roles. By 2005, the existence or non-existence of \(\TWh(v)\) had been established for all \(v\) except \(17\). Here we give two nonisomorphic examples of \(\TWh(17)\).
\end{abstract}

This article is completely AI generated, following my prompts.

\section{The existence problem}
In a game $[a,b\mid c,d]$, players $a,b$ play against $c,d$ and the
clockwise seating order is $(a,c,b,d)$. The six unordered pairs fall into
three classes, which we call \emph{roles}. Writing $xy$ for $\{x,y\}$, we have
\[
\begin{array}{ccl}
0 & ab,\;cd & \text{partners},\\
1 & ac,\;bd & \text{opponents of the first kind},\\
2 & ad,\;bc & \text{opponents of the second kind}.
\end{array}
\]
A triplewhist tournament $\TWh(v)$ on $v=4n$ or $4n+1$ players consists
of rounds of $n$ disjoint games. For $v=4n$ there are $v-1$ rounds,
with every player in every round. For $v=4n+1$ there are $v$ rounds,
with each player sitting out once. Every unordered pair of players must
occur exactly once in each of the three roles.

\begin{theorem}\label{thm}
There exist two nonisomorphic triplewhist tournaments on 17 players.
\end{theorem}
Combining this result with  Abel and Ge~\cite{AG}, we obtain the following.
\begin{corollary}
For $v\ge 4$, a $\TWh(v)$ exists if and only if $v\equiv 0$ or $1\pmod 4$
and $v\notin\{5,9,12,13\}$.
\end{corollary}

\subsection*{A permutation that cycles the roles}
Haanp\"a\"a~\cite{H} proved that a $\TWh(17)$ has no nonidentity
automorphism. An ordinary automorphism preserves each role. We use
a permutation of $V=\{0,\ldots,16\}$ together with a cyclic permutation
of the roles. Let
\begin{equation}\label{eq:rho}
 \rho=(2\;3\;4)(5\;6\;7)(8\;9\;10)(11\;12\;13)(14\;15\;16).
\end{equation}
Put $T[a,b\mid c,d]=[\rho a,\rho d\mid\rho b,\rho c]$ and apply $T$ to
rounds game by game. A pair of role $i$ maps to a pair of role $i+1$
modulo~3. For instance, in the fixed game $[1,2\mid 3,4]$ the partnership
$\{1,2\}$ maps to $\{1,3\}$ and then to $\{1,4\}$. Thus the three roles
occur in turn.

Write $R_r$ for the round with bye $r$. Both schedules $\A$ and $\B$, to be introduced below,
satisfy
\begin{equation}\label{eq:rot}
 R_{\rho r}=T(R_r).
\end{equation}
The rounds with byes 0 and 1 are fixed setwise. Since $T^3$ is the
identity, the remaining rounds fall into five orbits of size three.
Thus seven rounds suffice to specify either schedule.

Since $\rho$ permutes all unordered pairs, \eqref{eq:rot} also shortens
the verification. If every pair occurs once as partners, applying $T$
and $T^2$ shows that every pair occurs once in each opponent role.

\section{Two schedules}
\setlength{\intextsep}{9pt}
\setlength{\abovecaptionskip}{2pt}
Table~\ref{ta} gives all rounds of $\A$. For $\B$, keep rows 0 and 1 of
Table~\ref{tb} once each. For each other row $R_r$, adjoin $T(R_r)$ and
$T^2(R_r)$ with byes $\rho r$ and $\rho^2 r$, respectively.
\begin{table}[h!]
\centering
\caption{The complete schedule of $\A$.}\label{ta}
\smallskip
\renewcommand{\arraystretch}{1.00}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rcccc@{}}
\toprule
Bye & Game 1 & Game 2 & Game 3 & Game 4 \\
\midrule
0 & $[1,2\mid 3,4]$ & $[5,8\mid 11,14]$ & $[6,15\mid 9,12]$ & $[7,13\mid 16,10]$ \\
1 & $[0,3\mid 4,2]$ & $[5,12\mid 15,9]$ & $[6,10\mid 13,16]$ & $[7,14\mid 8,11]$ \\
\addlinespace[2pt]
2 & $[9,16\mid 15,14]$ & $[4,13\mid 12,11]$ & $[1,3\mid 8,6]$ & $[0,5\mid 7,10]$ \\
3 & $[10,15\mid 14,16]$ & $[2,12\mid 11,13]$ & $[1,7\mid 4,9]$ & $[0,8\mid 6,5]$ \\
4 & $[8,14\mid 16,15]$ & $[3,11\mid 13,12]$ & $[1,10\mid 5,2]$ & $[0,6\mid 9,7]$ \\
\addlinespace[2pt]
5 & $[0,16\mid 8,12]$ & $[1,15\mid 10,3]$ & $[4,11\mid 6,9]$ & $[2,7\mid 13,14]$ \\
6 & $[0,13\mid 14,9]$ & $[1,4\mid 16,8]$ & $[2,10\mid 12,7]$ & $[3,15\mid 5,11]$ \\
7 & $[0,10\mid 11,15]$ & $[1,9\mid 2,14]$ & $[3,5\mid 8,13]$ & $[4,12\mid 16,6]$ \\
\addlinespace[2pt]
8 & $[5,7\mid 9,13]$ & $[2,15\mid 6,4]$ & $[3,12\mid 14,10]$ & $[0,11\mid 16,1]$ \\
9 & $[6,11\mid 5,10]$ & $[3,2\mid 16,7]$ & $[4,8\mid 13,15]$ & $[0,1\mid 12,14]$ \\
10 & $[7,8\mid 12,6]$ & $[4,5\mid 3,14]$ & $[2,16\mid 9,11]$ & $[0,15\mid 1,13]$ \\
\addlinespace[2pt]
11 & $[1,14\mid 6,13]$ & $[3,7\mid 12,15]$ & $[0,2\mid 5,16]$ & $[4,10\mid 9,8]$ \\
12 & $[1,11\mid 15,7]$ & $[4,16\mid 5,13]$ & $[0,14\mid 3,6]$ & $[2,9\mid 8,10]$ \\
13 & $[1,5\mid 12,16]$ & $[2,11\mid 14,6]$ & $[0,7\mid 15,4]$ & $[3,8\mid 10,9]$ \\
\addlinespace[2pt]
14 & $[3,16\mid 7,6]$ & $[1,12\mid 9,5]$ & $[0,4\mid 10,11]$ & $[2,13\mid 15,8]$ \\
15 & $[4,7\mid 14,5]$ & $[1,6\mid 13,10]$ & $[0,12\mid 2,8]$ & $[3,9\mid 11,16]$ \\
16 & $[2,6\mid 5,15]$ & $[1,8\mid 7,11]$ & $[0,9\mid 13,3]$ & $[4,14\mid 10,12]$ \\
\bottomrule
\end{tabular*}
\end{table}

\begin{table}[h!]
\centering
\caption{Representatives of the round orbits of $\B$.}\label{tb}
\smallskip
\renewcommand{\arraystretch}{1.00}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rcccc@{}}
\toprule
Bye & Game 1 & Game 2 & Game 3 & Game 4 \\
\midrule
0 & $[1,2\mid 3,4]$ & $[5,8\mid 11,14]$ & $[6,15\mid 9,12]$ & $[7,13\mid 16,10]$ \\
1 & $[0,3\mid 4,2]$ & $[5,9\mid 12,15]$ & $[6,16\mid 10,13]$ & $[7,11\mid 14,8]$ \\
\addlinespace[2pt]
2 & $[4,10\mid 14,12]$ & $[0,7\mid 16,11]$ & $[1,15\mid 6,8]$ & $[3,9\mid 5,13]$ \\
5 & $[2,3\mid 14,9]$ & $[7,8\mid 15,13]$ & $[1,10\mid 12,16]$ & $[0,11\mid 6,4]$ \\
8 & $[1,3\mid 7,10]$ & $[5,12\mid 16,13]$ & $[0,4\mid 11,15]$ & $[2,14\mid 9,6]$ \\
11 & $[2,6\mid 5,7]$ & $[1,4\mid 13,12]$ & $[3,15\mid 14,16]$ & $[0,8\mid 10,9]$ \\
14 & $[4,13\mid 9,7]$ & $[3,12\mid 8,11]$ & $[2,15\mid 10,5]$ & $[0,6\mid 1,16]$ \\
\bottomrule
\end{tabular*}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm}]
In each table, row $r$ covers $V\setminus\{r\}$ once, and $T$ preserves
rows 0 and 1 setwise. Direct inspection gives~\eqref{eq:rot} for $\A$.
In each expanded schedule the $17\cdot4\cdot2=136$ partnerships
are distinct. For example, the partners of 0 in rows 1 through 16 of $\A$ are
\[
 3,5,8,6,16,13,10,11,1,15,2,14,7,4,12,9.
\]
By~\eqref{eq:rot} every pair also occurs once in each opponent role
(see Appendix~\ref{app}).

All 68 four-sets in $\A$ are distinct. In $\B$, the last games of rows 11, 12 and 13 are
\[
 [0,8\mid10,9],\qquad [0,10\mid9,8],\qquad [0,9\mid8,10].
\]
The other 65 four-sets occur once each. This distinction survives arbitrary
relabellings of players, rounds and roles.
\end{proof}

\section{A visualisation: hypergraphs on the rounds}\label{sec:graphs}
For a three-element set $X$ of players, let $S(X)$ be the set of rounds
in which all three sit at the same table. Each pair meets three times,
so $|S(X)|\leqslant 3$. Form a hypergraph on the 17 rounds by including
one edge $S(X)$ for every $X$ with $|S(X)|\geqslant 2$. Distinct triples with
the same support give parallel edges.

\begin{figure}[h!]
\centering
Schedule $\A$\par
\resizebox{\linewidth}{!}{%
\begin{tikzpicture}[x=0.01cm,y=-0.01cm]
\path[use as bounding box] (30,-314) rectangle (1798,314);
\draw[two] (90.000,-25.500) -- (315.000,-25.500);
\draw[two] (90.000,-8.500) -- (315.000,-8.500);
\draw[two] (90.000,8.500) -- (315.000,8.500);
\draw[two] (90.000,25.500) -- (315.000,25.500);
\draw[two] (315.000,0.000) -- (560.000,-210.000);
\draw[two] (315.000,0.000) -- (560.000,0.000);
\draw[two] (315.000,0.000) -- (560.000,210.000);
\draw[three] (1552.000,0.000) -- (1711.000,0.000);
\draw[three] (1483.000,39.837) -- (1403.500,177.535);
\draw[three] (1483.000,-39.837) -- (1403.500,-177.535);
\draw[ring] (1552.000,0.000) -- (1529.000,39.837) -- (1483.000,39.837) -- (1460.000,0.000) -- (1483.000,-39.837) -- (1529.000,-39.837) -- cycle;
\draw[ring] (1535.000,0.000) -- (1520.500,25.115) -- (1491.500,25.115) -- (1477.000,0.000) -- (1491.500,-25.115) -- (1520.500,-25.115) -- cycle;
\draw[two] (687.000,-58.000) -- (560.000,0.000);
\draw[two] (687.000,152.000) -- (560.000,210.000);
\draw[two] (687.000,-268.000) -- (560.000,-210.000);
\draw[two] (683.469,275.732) -- (556.469,217.732);
\draw[two] (690.531,260.268) -- (563.531,202.268);
\draw[two] (683.469,-144.268) -- (556.469,-202.268);
\draw[two] (690.531,-159.732) -- (563.531,-217.732);
\draw[two] (683.469,65.732) -- (556.469,7.732);
\draw[two] (690.531,50.268) -- (563.531,-7.732);
\draw[three] (1113.000,0.000) -- (943.000,0.000);
\draw[three] (1127.962,25.915) -- (943.000,210.000);
\draw[three] (1127.962,-25.915) -- (943.000,-210.000);
\draw[ring] (1195.000,0.000) -- (1174.500,35.507) -- (1133.500,35.507) -- (1113.000,0.000) -- (1133.500,-35.507) -- (1174.500,-35.507) -- cycle;
\draw[two] (943.000,0.000) -- (560.000,0.000);
\draw[two] (943.000,210.000) -- (560.000,210.000);
\draw[two] (943.000,-210.000) -- (560.000,-210.000);
\node[round] at (90.000,0.000) {0};
\node[round] at (315.000,0.000) {1};
\node[round] at (1711.000,0.000) {2};
\node[round] at (1403.500,177.535) {3};
\node[round] at (1403.500,-177.535) {4};
\node[round] at (687.000,-58.000) {5};
\node[round] at (687.000,152.000) {6};
\node[round] at (687.000,-268.000) {7};
\node[round] at (687.000,268.000) {8};
\node[round] at (687.000,-152.000) {9};
\node[round] at (687.000,58.000) {10};
\node[round] at (943.000,0.000) {11};
\node[round] at (943.000,210.000) {12};
\node[round] at (943.000,-210.000) {13};
\node[round] at (560.000,-210.000) {14};
\node[round] at (560.000,0.000) {15};
\node[round] at (560.000,210.000) {16};
\end{tikzpicture}%
}
\par\medskip
Schedule $\B$\par
\resizebox{\linewidth}{!}{%
\begin{tikzpicture}[x=0.01cm,y=-0.01cm]
\path[use as bounding box] (30,-314) rectangle (1798,314);
\draw[two] (90.000,-25.500) -- (315.000,-25.500);
\draw[two] (90.000,-8.500) -- (315.000,-8.500);
\draw[two] (90.000,8.500) -- (315.000,8.500);
\draw[two] (90.000,25.500) -- (315.000,25.500);
\draw[two] (487.000,-218.500) -- (655.000,-218.500);
\draw[two] (487.000,-201.500) -- (655.000,-201.500);
\draw[two] (487.000,-8.500) -- (655.000,-8.500);
\draw[two] (487.000,8.500) -- (655.000,8.500);
\draw[two] (487.000,201.500) -- (655.000,201.500);
\draw[two] (487.000,218.500) -- (655.000,218.500);
\draw[two] (655.000,-8.500) -- (834.000,-8.500);
\draw[two] (655.000,8.500) -- (834.000,8.500);
\draw[two] (655.000,201.500) -- (1035.000,201.500);
\draw[two] (655.000,218.500) -- (1035.000,218.500);
\draw[two] (655.000,-218.500) -- (1035.000,-218.500);
\draw[two] (655.000,-201.500) -- (1035.000,-201.500);
\draw[two] (834.000,0.000) -- (1035.000,210.000);
\draw[two] (834.000,0.000) -- (1035.000,-210.000);
\draw[two] (1035.000,210.000) -- (1035.000,-210.000);
\draw[three] (1520.000,0.000) -- (1593.000,0.000);
\draw[three] (1403.000,67.550) -- (1366.500,130.770);
\draw[three] (1403.000,-67.550) -- (1366.500,-130.770);
\draw[ring] (1520.000,0.000) -- (1481.000,67.550) -- (1403.000,67.550) -- (1364.000,0.000) -- (1403.000,-67.550) -- (1481.000,-67.550) -- cycle;
\draw[ring] (1508.000,0.000) -- (1475.000,57.158) -- (1409.000,57.158) -- (1376.000,0.000) -- (1409.000,-57.158) -- (1475.000,-57.158) -- cycle;
\draw[ring] (1496.000,0.000) -- (1469.000,46.765) -- (1415.000,46.765) -- (1388.000,0.000) -- (1415.000,-46.765) -- (1469.000,-46.765) -- cycle;
\draw[ring] (1484.000,0.000) -- (1463.000,36.373) -- (1421.000,36.373) -- (1400.000,0.000) -- (1421.000,-36.373) -- (1463.000,-36.373) -- cycle;
\draw[ring] (1472.000,0.000) -- (1457.000,25.981) -- (1427.000,25.981) -- (1412.000,0.000) -- (1427.000,-25.981) -- (1457.000,-25.981) -- cycle;
\draw[ring] (1460.000,0.000) -- (1451.000,15.588) -- (1433.000,15.588) -- (1424.000,0.000) -- (1433.000,-15.588) -- (1451.000,-15.588) -- cycle;
\draw[two] (1593.000,0.000) -- (1742.000,0.000);
\draw[two] (1366.500,130.770) -- (1292.000,259.808);
\draw[two] (1366.500,-130.770) -- (1292.000,-259.808);
\draw[two] (1296.250,-267.169) -- (1746.250,-7.361);
\draw[two] (1287.750,-252.446) -- (1737.750,7.361);
\draw[two] (1300.500,-259.808) -- (1300.500,259.808);
\draw[two] (1283.500,-259.808) -- (1283.500,259.808);
\draw[two] (1746.250,7.361) -- (1296.250,267.169);
\draw[two] (1737.750,-7.361) -- (1287.750,252.446);
\node[round] at (90.000,0.000) {0};
\node[round] at (315.000,0.000) {1};
\node[round] at (487.000,-210.000) {2};
\node[round] at (487.000,0.000) {3};
\node[round] at (487.000,210.000) {4};
\node[round] at (655.000,0.000) {5};
\node[round] at (655.000,210.000) {6};
\node[round] at (655.000,-210.000) {7};
\node[round] at (834.000,0.000) {8};
\node[round] at (1035.000,210.000) {9};
\node[round] at (1035.000,-210.000) {10};
\node[round] at (1593.000,0.000) {11};
\node[round] at (1366.500,130.770) {12};
\node[round] at (1366.500,-130.770) {13};
\node[round] at (1292.000,-259.808) {14};
\node[round] at (1742.000,0.000) {15};
\node[round] at (1292.000,259.808) {16};
\end{tikzpicture}%
}
\caption{Repeated triples of players. Each numbered vertex is a round,
labelled by its bye. A line between two vertices represents one triple
occurring in exactly those two rounds. At a three-way junction each
hollow hexagon represents one triple occurring in the three incident
rounds. The junctions in Schedule $\A$ have multiplicities one and two.
The junction in Schedule $\B$ has multiplicity six.}\label{fig}
\end{figure}

The four lines joining 0 and 1 in both panels represent
$\{2,3,4\}$, $\{8,11,14\}$, $\{9,12,15\}$ and $\{10,13,16\}$.
In $\A$, rounds $11,12,13$ share $\{8,9,10\}$, while rounds $2,3,4$
share $\{11,12,13\}$ and $\{14,15,16\}$. In $\B$, rounds $11,12,13$
share $\{5,6,7\}$, $\{14,15,16\}$ and all four triples contained in
the repeated four-set $\{0,8,9,10\}$.

Let $n_i$ count the triples occurring in exactly $i$ rounds. Each game
contributes four triples, so $n_1+2n_2+3n_3=68\binom43=272$. The values of $(n_1,n_2,n_3)$ are
$(225,19,3)$ for $\A$ and $(198,28,6)$ for $\B$. Hence Figure~\ref{fig}
shows 22 edges and hyperedges (three-way junctions) for~$\A$ and 34 for $\B$, counting multiplicities.

Counting round vertices, the components have orders $14,3$ in $\A$
and $9,6,2$ in $\B$. Any isomorphism of schedules induces an isomorphism
of these hypergraphs, so the component orders give a second proof of
nonisomorphism. Moreover, $S(\rho X)=\rho S(X)$ by~\eqref{eq:rot},
so $\rho$ is an automorphism of both hypergraphs.

\section{How the constructions were found}
The symmetry in~\eqref{eq:rot} reduces the search to five rounds once the
two fixed rounds have been chosen. We first describe how to impose the
pair conditions on these five rounds, then how to search for the games.

\subsection{Reducing the pair conditions}
Consider the action on a pair with a specified role,
\[
   (\{x,y\},c)\longmapsto (\{\rho x,\rho y\},c+1\bmod 3).
\]
Every orbit has size three and contains one partnership. We use that
partnership, the unordered pair $\{\rho^{-c}x,\rho^{-c}y\}$, as the
\emph{name} of the orbit. There are $\binom{17}{2}=136$ names. The
two fixed rounds account for 16 of them. The remaining 120 must be
covered by the 20 games representing the rounds with byes
$2,5,8,11,14$. Each game must supply six distinct names, and each name
must be used exactly once across the 20 games.

\subsection{Choosing the shapes of the games}
Label the five moving orbits of $\rho$ by $0,\ldots,4$ in the order in
which the cycles are displayed in \eqref{eq:rho}. Give the fixed players 1 and 0
labels 5 and 6, respectively. Replace each player in a game by its
orbit label and sort the labels to obtain a word. For instance,
$[9,16\mid15,14]$ gives $2444$. We restricted the search by requiring
three of the moving orbits to occur intact, each in a representative game.

Applying a power of $\rho$ preserves orbit labels. Thus the 120 unused
names prescribe the counts of unordered pairs of labels in the 20 words.
Each fixed round has one game containing all three players of label 0
and one fixed player. Its other three games use one player of each
label from 1 to 4. Subtracting the partnerships in these two rounds from
all pairs gives the following counts per label pair.
\[
\begin{array}{c|ccccccc}
 \text{labels} &00&ii&0i&ij&0s&is&56\\ \hline
 \text{count} &1&3&9&7&2&3&1
\end{array}
\qquad
\begin{gathered}
 1\leqslant i,j\leqslant 4,\quad i\neq j,\\ s\in\{5,6\}.
\end{gathered}
\]
For example, of the nine pairs between two distinct moving orbits with
nonzero labels, each fixed round uses one as a partnership, leaving seven.

In a representative round each label must occur as often as the size
of its orbit, less one for the label of the bye. We matched lists of
three rounds with lists of two rounds by complementary pair counts.
We then retained only the multiset of 20 words, allowing the assignment
to rounds to change. For $\A$ this multiset is
\[
\begin{array}{*{10}{c}}
0014&0114&0123&0125&0134&0134&0146&0222&0234&0234\\
0236&0245&0333&1123&1126&1235&1345&2346&2444&3456.
\end{array}
\]

\subsection{Lifting the words to games}
For each word, enumerate games on actual players and discard those
that repeat a name or use a name from a fixed round. Group the survivors
by word and set of six names. Solve two exact-cover problems in succession.
First choose groups that cover the 120 names exactly once with the
prescribed word multiplicities. Then choose one game from each group and
assign it to a representative round so that each player other than the
bye occurs once in that round. The tables certify existence independently
of the search.

\appendix
\section{Direct verification}\label{app}
For either table, let \texttt{R} be a Python dictionary mapping each
printed bye to a list of four tuples \texttt{(a,b,c,d)} in the order
shown. The first loop checks the ten derived rows in Table~\ref{ta} or
generates them for Table~\ref{tb}. The remaining code checks the three
roles separately and computes the edge multiplicities in
Figure~\ref{fig}. Run with assertions enabled.

\begingroup\small
\begin{verbatim}
from collections import Counter, defaultdict
from itertools import combinations

def p(x):
    return x if x < 2 else x + 1 if x % 3 != 1 else x - 2

def check(R):
    R = dict(R)
    for r in (2, 5, 8, 11, 14):
        for _ in range(2):
            row = [(p(a), p(d), p(b), p(c)) for a,b,c,d in R[r]]
            r = p(r)
            actual = R.setdefault(r, row)
            assert actual == row
    V = range(17)
    assert set(R) == set(V)
    roles = [Counter() for _ in range(3)]
    blocks, support = Counter(), defaultdict(list)
    for r in V:
        assert sorted(x for g in R[r] for x in g) == [
            x for x in V if x != r]
        for a,b,c,d in R[r]:
            B = tuple(sorted((a,b,c,d)))
            blocks[B] += 1
            for X in combinations(B, 3):
                support[X].append(r)
            for C, (x,y,z,w) in zip(roles, [(a,b,c,d),
                                            (a,c,b,d),
                                            (a,d,b,c)]):
                C[min(x,y), max(x,y)] += 1
                C[min(z,w), max(z,w)] += 1
    assert all(C == Counter(combinations(V, 2)) for C in roles)
    edges = Counter(tuple(s) for s in support.values() if len(s)>1)
    return Counter(blocks.values()), Counter(map(len, support.values())), edges
\end{verbatim}
\endgroup

\noindent
The first counter gives the number of four-sets of each multiplicity.
It is $\{1:68\}$ for $\A$ and $\{1:65,3:1\}$ for $\B$. The second gives
the corresponding counts for triples that occur at least once. The last
counter is indexed by increasing tuples of round labels. In particular,
the entries for $(11,12,13)$ are 1 and 6, respectively.

\end{document}